\documentclass[12pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{colonequals}
\definecolor{notelink}{RGB}{20,79,109}
\usepackage[colorlinks,linkcolor=notelink,citecolor=notelink,urlcolor=notelink]{hyperref}

\newcounter{notepart}

\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{algorithm}[theorem]{Algorithm}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{conj}[theorem]{Conjecture}

\renewcommand{\epsilon}{\varepsilon}

\title{Mechanistic Estimation for $k$-SAT}

\begin{document}

\author{Steven Heilman and Greta Panova}
\thanks{
Department of Mathematics, 
University of Southern California,
Los Angeles, CA 90089\\
stevenmheilman@gmail.com, gpanova@usc.edu\\
S. H. is supported by NSF grant CCF AF 2448108.  G.P. was partially supported by NSF grants CCF 2302174 and DMS 2348843.  Part of this work was completed while S. H. visited the Alignment Research Center, whom we thank for helpful discussions.  This work was also supported in part by a grant of access to OpenAI models through the ChatGPT for Academic Researchers program.\\
Keywords: AI Safety, $k$-SAT, CNF, mechanistic estimation, interpretability
}


\begin{abstract}
For each fixed $k\geq1$ and $\epsilon>0$, we give a deterministic algorithm that estimates the satisfying fraction of every
$k$-SAT formula, with squared error at most the variance of a sample mean of $\lceil\epsilon^{-2}\rceil$
uniform assignments to the formula. Its run time is \( (\epsilon^{-2})^{o(1)}s\) for a clause list of size \(s\) and it uses no advice string.  This algorithm analyzes the structure of the $k$-SAT formula itself, hence the algorithm can be described as mechanistic.  The algorithm exceeds the performance of random sampling, thereby resolving the special case of the Alignment Research Center (ARC)'s Matching Sampling Principle for $k$-SAT.  This principle is motivated by interpretability in AI safety: resolving its more general case can lead to understanding of the inner workings of a neural network.

The algorithm combines sunflower decompositions (via the Erd\H{o}s-Rado sunflower lemma) with
subexponential SAT algorithms (from the disproof of the Exponential Time Hypothesis). 
\end{abstract}

\maketitle

\section{Introduction}\label{sec:I:1}

Interpretability in AI safety aims to understand the inner workings of neural networks from their weights. The ultimate goal is to look for potential malevolent behaviors.

However,  understanding a neural network's function from its weights is difficult at present.  A simpler and more achievable goal is to estimate the probability that the network's output exceeds a threshold value.  This goal can be achieved by random sampling, via a sample mean.  However, random sampling does not elucidate the inner workings of the neural network, so the simpler goal may not inform the original goal.  

Yet, the simpler goal can be informative if we modify it and require the estimator to use the structure of the neural network itself.  That is, ``mechanistic'' sampling of the neural network exceeding a threshold value can be a preliminary goal to understanding the network's inner workings.  Even though the concept of a mechanistic estimator is not well-defined, ARC's matching sampling principle \cite{I.1} asks for such an estimator for a neural network's threshold events.

As a first step towards that goal, we resolve ARC's matching sampling principle (MSP) for $k$-SAT formulas, which replace neural networks in the original MSP statement.  The estimator we use is mechanistic, since it uses the structure of the $k$-SAT formula itself, without any randomness (i.e. no random sampling, or derandomized variants of random sampling).

Let us now state ARC's MSP \cite{I.1} more precisely.  Let $F_\theta\colon\{0,1\}^m\times\{0,1\}^n\to\mathbb{R}$ be a neural network with weights $\theta$, viewed as a function on pairs $(c,x)$ with $c\in\{0,1\}^m$ (referred to as a context string) and $x\in\{0,1\}^n$ (referred to as the input to the neural network).  Let $T(F_\theta)$ be the maximum amount of time (over all $c,x$) that it takes to compute the output $F_\theta(c,x)$.  For each $c\in\{0,1\}^m$, define mean and variance functions  
\[
\mu_F(c)\colonequals2^{-n}\sum_{x\in \{0,1\}^n}F(c,x),
\qquad
v_F(c)\colonequals2^{-n}\sum_{x\in \{0,1\}^n}
\bigl(F(c,x)-\mu_F(c)\bigr)^2.
\]
\begin{conj}[{ARC's MSP, \cite{I.1}}]\label{conj1}
For any $F=F_\theta$, there exists a mechanistic estimator $G$ which is a function of $F,\theta,\pi,c,\epsilon$ (where $\pi\in\{0,1\}^*$ is called an advice string) such that, for all weights $\theta$, $\exists$ $\pi\in\{0,1\}^{*}$ with $|\pi|\le O(|\theta|)$ such that, for all $0<\epsilon<1$, the computation of the estimator can be completed in time $O(\epsilon^{-2}T(F))$ for every $c\in\{0,1\}^m$, and
\begin{equation}\label{msp}
2^{-m}\sum_{c\in \{0,1\}^m}
\bigl(G(F,\theta,\pi,c,\varepsilon)-\mu_F(c)\bigr)^2
\le\epsilon^{2}
2^{-m}
\sum_{c\in \{0,1\}^m}v_F(c).
\end{equation}
\end{conj}

ARC describes an estimator derived
deductively from the model's internal structure as ``mechanistic'' \cite{I.1}.

In this paper, we replace the neural network $F$ with a $k$-SAT formula.  That is, \(F_{\theta}(c,x)\) is the truth value of a conjunction of clauses of width at most \(k\).  Conjecture \ref{conj1} is further modified by removing $c$, and replacing $\theta$  by the $k$-SAT formula.

\begin{theorem}\label{thm:main}
For each fixed integer $k\geq1$ and $\epsilon,\eta>0$, there is a deterministic algorithm, which, given any $k$-SAT formula $F$ consisting of $s$ clauses,  runs in time $O_{k,\eta}(s\epsilon^{-2\eta})$ and outputs a real number $a\geq0$ with 
\[
p(F)-\epsilon^2\leq a\leq p(F),
\]
where $p(F)$ is the fraction of satisfying assignments of $F$.  Also, $(a-p(F))^2\leq \epsilon^2 p(F)(1-p(F))$.
\end{theorem}

Comparing Theorem \ref{thm:main} to Conjecture \ref{conj1}, note that the time to evaluate the output of a $k$-SAT formula with $s$ clauses (in the worst case, by naively scanning the clause list) is at least $s$, so choosing $\eta\leq1$ recovers the run time from Conjecture \ref{conj1}.  Also, Theorem \ref{thm:main} does not require an advice string $\pi$.

In fact, we show a stronger result in Section \ref{sec:I:3}: for every fixed \(k\), for any $B\geq2$, a single deterministic, advice-free algorithm runs in time \(sB^{o_k(1)}\) and returns \(a\) satisfying
\[
0\le p(F)-a\le \frac{1}{2^kB},
\qquad
(a-p(F))^2\le\frac{p(F)(1-p(F))}{B}.
\]

\subsection{Previous Related Work}

Our algorithm combines Trevisan's packing-versus-hitting-set
decomposition~\cite{I.2} with the sunflower-based sparsification
technique of Impagliazzo--Paturi--Zane~\cite{I.4}.

Hirsch~\cite{Hir98} and Trevisan~\cite{I.2}
developed deterministic algorithms exploiting the structure of formulas
with many satisfying assignments, with Trevisan's approximation algorithm
using a packing-versus-hitting-set decomposition.  Trevisan \cite{I.2} gives a deterministic additive approximation of $p(F)$ in time linear in the formula size and
polynomial in the inverse additive tolerance for fixed width.  Here the power of the inverse
tolerance can be made arbitrarily small. The distinction matters since the polynomial in Trevisan's result does not have a runtime sufficient to prove Theorem \ref{thm:main}. Our asymptotic improvement uses the deterministic subexponential SAT algorithms from October 2026 \cite{I.5,I.6}; see e.g. \cite[Theorem 1]{I.5}.

Our sunflower decomposition
builds on the sparsification framework of Impagliazzo--Paturi--Zane~\cite{I.4},
its quantitative refinement by Calabro--Impagliazzo--Paturi~\cite{CIP06},
and its counting-preserving formulation by Dell et al.~\cite{DHMTW14}.
Related applications of sunflowers to satisfaction probabilities include
the approximate DNF sparsification of
Gopalan--Meka--Reingold~\cite{GMR13} and the threshold algorithms of
Akmal--Williams~\cite{AW22} and Tantau~\cite{tantau}.  Moreover, variants of the sunflower decomposition were used in the deterministic subexponential SAT algorithms from October 2026 \cite{I.5,I.6}.

Hilton et al.~\cite{HBC26} report a mechanistic estimator with finite cumulative squared error for the satisfying fraction of a \textit{random} $k$-CNF formula. Our guarantee is pointwise in the formula, i.e. a deterministic result. For each fixed $k$, every $k$-CNF formula $F$ and every integer $B\geq 1$, our deterministic estimator $a$ satisfies $(a-p(F))^2\leq p(F)(1-p(F))/B$ in time $sB^{o_k(1)}$, where $s$ is the number of clauses of $F$.

\subsection{Sketch of the Proof}

Theorem \ref{thm:main} uses a decomposition of the discrete hypercube $\{0,1\}^n$ into different pieces, using sunflower decompositions.  For one family of pieces, the satisfying probability of the formula $F$ is at most $\delta$.  On the remaining pieces, we use exact counting of satisfying assignments, where each piece has $O(\log(1/\delta))$ active variables.  Subexponential SAT algorithms then have runtime $o(1/\delta)$.  By choosing $\delta$ appropriately, we can then obtain both a good run time, and a good approximation, simultaneously.  That is, the subexponential SAT algorithm is crucial for the selection of parameters.

\subsection{Future Directions}  Conjecture \ref{conj1} remains open.  It remains a challenge to formally define a mechanistic estimator in a general setting.  It would be interesting to perhaps approximate a neural network by a $k$-SAT formula, and thereby extend Theorem \ref{thm:main} to a more general setting.

\subsection{Lean Formalization}  The main results have been formalized in Lean at: \url{https://github.com/sheilman77/mspksat}.

\subsection{AI Usage}  ChatGPT Astra 6.1 was used in the development of this manuscript. 
The authors chose the problem and its formulation, chose to focus on $k$-SAT as having a more straightforward ``mechanistic'' definition, and developed the algorithm in conversations with the model unraveling the disproof of ETH. Everything in this paper has been understood and verified by the authors.


\section{Preliminaries: Sunflowers}

\[
\begin{aligned}
&(\,\underbrace{x}_{\text{core}}\lor \underbrace{a\lor b}_{\text{first petal}}),\\
&(\,\underbrace{x}_{\text{core}}\lor \underbrace{\neg \,c\lor d}_{\text{second petal}}),\qquad\text{Example of a sunflower with $j=h=3$, $|C|=1$}\\
&(\,\underbrace{x}_{\text{core}}\lor \underbrace{e\lor\neg f}_{\text{third petal}}).
\end{aligned}
\]

Let $j,h\geq2$ be integers.  A \textbf{sunflower} consists of \(h\)
distinct clauses of width \(j\), each the disjoint union of the same nonempty set (core) \(C\) of signed literals and
a nonempty petal. In this case, we say the sunflower has width $j$.  The variable sets of the petals are pairwise disjoint and avoid \(C\). 

Clauses are assumed to be distinct, nontautological sets of literals (no clause has both a variable and its negation).  Also, the variables of $C$ are assumed to be disjoint.

Let $s$ be the number of clauses of a $k$-SAT formula $F$.

\begin{lemma}[Algorithmic variant of {\cite[Corollary 3.2]{tantau}}]\label{sunlem}
There is a fixed
constant
\begin{equation}\label{djdef}
d_{j}(h)\colonequals2^{j}(j-1)!h^{j-1},
\end{equation}
such that, if a variable occurs in more than \(d_{j}(h)\) width-\(j\) clauses, then this variable is contained in the core of a sunflower of width $j$ with $h$ clauses.  Moreover, this sunflower can be found with $O_k(s)$ operations on words.
\end{lemma}
\begin{proof}
We give an algorithmic proof by constructing the core iteratively starting with $C=\emptyset$.  Let $x$ be a variable occurring in more than $d_j(h)$
clauses of width $j$. Among these clauses, choose the
more frequent of $x$ and $\neg x$ (breaking ties
arbitrarily), say $\neg x$, and add it to the initial
core $C$, restricting to those clauses containing
$\neg x$.  Greedily select petals from these clauses with disjoint variable sets.  Suppose petals currently have length $r$.  If the number of selected petals is less than \(h\) and cannot be extended, then there is a set $U$ of at most \(r(h-1)\) variables from those petals such that every remaining petal contains at least one variable from $U$ (i.e. $U$ is the union of variables in the selected petals).  
Since the union of the selected petals contains at most \(r(h-1)\) variables and meets every petal on the current petal list, every petal meets at least one of \(2r(h-1)\) possible signed literals. Thus some signed literal occurs in at least a \(1/(2r(h-1))\) fraction of the current list of petals.

Adjoin this literal to the core $C$ and restrict again to clauses containing $C$.  Continue this iterative core selection procedure, so that $r$ is decreased by one at each iteration.  If the sunflower is ever found, the search procedure can terminate as soon as $h$ disjoint petals
are found, possibly at $r = 1$.  If this procedure continued through \(r=1\) (i.e. the procedure failed to find $h$ disjoint petals even when each petal had just one literal left, so it added the last literal to the core), the displayed choice of
\(d_{j}(h)\) would leave more than one distinct clause with the same full core.  

That is, each time the search fails at petal width \(r\), it retains at least a fraction \(1/[2r(h-1)]\) of the current list. Thus, if it failed at every width from \(j-1\) down through \(1\), the final list of clauses would contain a fraction of at least
\[
\frac 12\prod_{r=1}^{j-1}\frac{1}{2r(h-1)}
=\frac{1}{2^j(j-1)!(h-1)^{j-1}}
\]
of the initial number of clauses.  So, the final list of clauses has at least two of them.  But the final list of clauses would contain at most one clause (since all of its literals were fixed and we eliminated duplicate clauses at the outset).  To remove the contradiction, we conclude that the iterative procedure terminated before $r$ took the value $1$, or exactly when $r$ took the value $1$.  That is, the greedy procedure succeeds while the petals are nonempty.

Each iteration requires $O(ks)$ word operations, using
indexed arrays to record variable occurrences and the
variables belonging to previously selected petals.
Since there are at most $k$ iterations, the entire
procedure requires $O(k^2s)=O_k(s)$ word operations.

\end{proof}

\begin{remark}
The Erd\H{o}s-Rado sunflower theorem states that in a collection of more than $j!(h-1)^j$ distinct $j$-element sets there will be a sunflower (a collection of sets such that every two intersect in the same core set)  with $h$ petals. Their famous sunflower conjecture states that there exists a constant $C_h$, such that among any $C_h^j$-many $j$-element sets there is always a sunflower with $h$ petals. It was proven in \cite{oai}, but the proof does not appear to be algorithmic, and even if it were algorithmic, the improved constants might be inconsequential for Theorem \ref{thm:main}.
\end{remark}

\section{The Main Algorithm}\label{sec:I:2}

Let $p(F)$ denote the fraction of satisfying assignments for the $k$-SAT formula $F$, i.e.
\begin{equation}\label{pdef}
p(F)\colonequals2^{-n}\sum_{\alpha\in\{0,1\}^n} 1_{\{F(\alpha)=1\}}.
\end{equation}
Let \(s\) denote the size of the indexed clause
list. We use the following exact counting result, which disproved the Exponential Time Hypothesis.

\begin{theorem}[{\cite{I.5, I.6}}]\label{eth}
For each fixed
\(k\), the number of satisfying assignments of a width-\(k\) CNF on \(n\) variables and \(m\) clauses can be counted deterministically in
\(\operatorname{poly}_{k}(n,m)2^{o_k(n)}\) time.
\end{theorem}

\begin{algorithm}[\textbf{Main Branching and Pruning Algorithm}]\label{alg1}

The algorithm below recursively branches and prunes an input $k$-SAT formula $F$.  The output is a partition of $\{0,1\}^n$ into $\ell$ pieces, where some pieces are denoted as ``discarded'' and others have an associated formula $H$ where $p(H)$ is evaluated exactly.

In every formula remove
tautological clauses, repeated literals, duplicate clauses and clauses containing another clause.
Output
zero if there is an empty clause. Output 1 for an empty formula $F$.  Return zero on a discarded branch.

Fix integers \(h_2,\ldots,h_k\geq2\) and \(K\ge1\).  Initially, we set $H\colonequals F$, but later we will perform the following procedure for other formulas $H$, where $H$ may contain clauses of different widths.

We will split up the set of variable assignments $\alpha$ in \eqref{pdef} above by throwing out some of them and estimating others.

\textbf{Perform the following recursion for a formula $H$}.
The first step of this procedure is: greedily select clauses from $H$ that share no variables with those already selected. If this gives \(K\) clauses, stop processing \(H\), and remove it from consideration.  Since these $K$ clauses are disjoint and of length at most $k$, the true satisfying fraction of \(H\) is at most \((1-2^{-k})^K\).  That is, discarding $H$ introduces a small error in the satisfaction probability.

If the greedy search finds fewer than $K$ disjoint clauses, we then search for a sunflower, using Lemma \ref{sunlem}.  Choose the smallest width \(j\ge2\) for which some variable occurs in more than \(d_j(h_j)\) width-\(j\) clauses of \(H\). If there is no such \(j\), compute the satisfying fraction of \(H\) exactly and return it, using Theorem \ref{eth}. Otherwise, find \(h_j\) clauses with a common core \(C\) and petals \(P_1,\ldots,P_{h_j}\). Writing \(R\) for the conjunction of all the other clauses, we have
   \[
   H=R\land\bigwedge_{i=1}^{h_j}(C\lor P_i).
   \]

We now split into cases according to whether \(C\) is true or false.  (That is, we split into cases according to $C(\alpha)=1$ or $C(\alpha)=0$, which therefore splits the sum \eqref{pdef} into disjoint pieces.)  Write \(C=\ell_1\lor\cdots\lor\ell_r\) with $r=|C|$.
\begin{itemize}
\item ($C$-true) If \(C\) is true, all the selected clauses are satisfied. So, process the equivalent pruned formula \(H_+\colonequals R\land C\).
\item ($C$-false) If \(C\) is false, each \(\ell_t\) must be false (by definition of $C$) and every petal must be satisfied if $H$ is satisfied. Process the branched formula\[
     H_-\colonequals R\land\bigwedge_{t=1}^{r}\neg\ell_t
              \land\bigwedge_{i=1}^{h_j}P_i.
     \]
     \end{itemize}
Apply the above recursion to \(H_+\) and \(H_-\) and add the two returned values. Every assignment satisfying \(H\) satisfies exactly one of these two formulas, so splitting into these two cases introduces no error in computing the number of satisfying assignments.

\end{algorithm}

\section{Proof of the Main Theorem}\label{secpro}

We now prove Theorem \ref{thm:main}, restated as Theorem \ref{thm:I:2.1}.

\begin{theorem}\label{thm:I:2.1}
\textit{For each fixed \(k\ge 1\) and each fixed \(\eta >0\), there is a deterministic algorithm which takes
any width-\(k\) CNF \(F\) and an integer \(B\ge 2\), runs in \(O_{k,\eta}(sB^{\eta})\) time, and returns a
dyadic \(a\) such that}
\[
0\le a\le p(F),\qquad p(F)-a\le B^{-1}.
\]
\end{theorem}

\begin{proof}
The case \(k=1\) permits direct counting, so suppose \(k\ge 2\).

\textbf{Step 1. Counting recursive paths (analysis of Algorithm \ref{alg1}).} 

The first goal is to bound how many formulas Algorithm \ref{alg1} can produce.  

Start with the original formula $F$ and keep track of the split into cases according to the truth value of $C$.  If $C$ is true, add $C$ as a clause, as in the definition of $H_+$. If $C$ is false, add the negation of each core literal as a unit clause and add each of the \(h_j\) petals as a clause, as in the definition of $H_-$. Here \(j\) is the width of the clauses forming the sunflower. After either choice, remove duplicate clauses and any clause that contains another clause.

Keep track of the clauses added by marking clauses. Initially all clauses are unmarked. Whenever a split adds a clause that was absent immediately before the split, mark it. If two copies of a clause coincide, keep one copy and preserve its mark. A previously marked clause can therefore disappear only when a newly added clause is a strict subset of it. Indeed, if that smaller clause had already been present, the larger clause would already have been removed by definition of Algorithm \ref{alg1}.

Using \eqref{djdef}, define
\begin{equation}\label{diddef}
D_1\colonequals2,\qquad D_i\colonequals d_i(h_i)+1\quad\forall\,2\le i\le k.
\end{equation}
At every iteration of Algorithm \ref{alg1}, each variable occurs in at most \(D_i\) marked clauses of width \(i\). Let us prove this claim.  For \(i=1\), clauses have width $1$, so the only possible clauses on a variable \(x\) are \(x\) and \(\neg x\), hence the claim follows. For \(i\ge2\), a split in Algorithm \ref{alg1} can add a width-\(i\) clause only when the sunflower has width \(j>i\) (since in either split case, the added clauses decrease in size). Since the algorithm chose the smallest width eligible for splitting, immediately before this split each variable occurred in at most \(d_i(h_i)\) clauses of width \(i\). The split increases that occurrence count by at most one per variable. (The $C$ true case adds a single clause, and the $C$ false case adds petals on pairwise disjoint variable sets and width one clauses on variables outside the petals.)

We now upper bound the number of clauses that could have been added in Algorithm \ref{alg1}.  Consider any sequence of choices ending with a formula \(H\) whose greedy packing contains fewer than \(K\) clauses (that is, the first part of Algorithm \ref{alg1} occurs). Let \(N_i\) be the total number of width-\(i\) marks created during the Algorithm \ref{alg1} procedure, including marks on clauses subsequently removed.

The variables in the packing form a set $U$ of fewer than \(kK\) variables meeting every clause of \(H\) (as a consequence of the packing being inclusion-maximal with disjoint clauses). Each $x\in U$ meets at most \(D_i\) marked width-\(i\) clauses, by the above definition of $D_i$. Thus, the number of marked width $i$ clauses still in $H$ is at most \(|U|D_i\leq kKD_i\).

We now count the marked clauses that were deleted in Algorithm \ref{alg1}.  Assign each deleted marked clause \(Q\) to one newly added strict subclause \(P\subsetneq Q\) that caused its removal to occur. Fix any variable of \(P\). Every clause assigned to \(P\) contained that variable immediately before the deletion, when at most \(D_i\) marked width-\(i\) clauses contained it. Thus each newly added clause of width less than \(i\) accounts for at most \(D_i\) such deletions. Adding the marks still present to those deleted gives
\begin{equation}\label{nibd}
N_i\le D_i\left(kK+\sum_{r<i}N_r\right)\le C_iK,
\qquad
C_i\colonequals D_i\left(k+\sum_{r<i}C_r\right),
\qquad C_1\colonequals D_1 k = 2k,
\end{equation}
where the second inequality follows by induction on \(i\), and an empty sum is zero by definition.

We now count the choices made. Write \(\widetilde C\colonequals\sum_{i=1}^k C_i\). Every choice of alternative in Algorithm \ref{alg1} adds at least one fresh clause, so the chosen sequence of alternatives uses at most \(\widetilde CK\) choices. Moreover, every $C$-false case at width \(j\) adds \(h_j\) fresh petals, all of width less than \(j\).

We now specify the thresholds used by Algorithm \ref{alg1}. Fix an integer \(D\ge2\) and, in increasing order of \(j=2,\ldots,k\), set
\begin{equation}\label{hjdef}
h_j\colonequals\left\lceil D\left(1+\sum_{r<j}C_r\right)\right\rceil.
\end{equation}
These thresholds are chosen before starting Algorithm \ref{alg1}. If the $C$-false choice was made \(b_j\) times at width \(j\), its petals alone account for \(b_jh_j\) marks. Consequently, as in the $N_i$ upper bound,
\[
b_jh_j
\le \sum_{r<j}N_r
\stackrel{\eqref{nibd}}{\le} K\sum_{r<j}C_r,
\qquad\text{so}\qquad b_j\stackrel{\eqref{hjdef}}{\le} K/D.
\]
Summing over the widths, the number of $C$-false choices is at most \(kK/D\), i.e.
\begin{equation}\label{bbd}
b_2+\cdots+b_k\leq(k-1)\frac{K}{D}\leq kK/D.
\end{equation}

We now count the number of completed sequences, i.e. choices of alternatives in Algorithm \ref{alg1} when the last formula is discarded or kept for exact counting. If there was at least one split, the formula immediately before the final split had packing size below \(K\), since the algorithm proceeded to split it. Apply the preceding bounds up to that formula and then include the final choice. Every completed sequence of choices therefore has a number of choices $t$ at most the total number of fresh clauses added among those choices, i.e. \(t-1\leq \sum_{i=1}^{k}N_i\leq K\sum_{i=1}^{k}C_i=\widetilde C K\) by \eqref{nibd} and contains a number of $C$-false choices at most \(\lfloor kK/D\rfloor+1\) by \eqref{bbd}. These bounds also cover the case in which the original formula requires no split.  Denote $L\colonequals\lceil \widetilde C K\rceil+1$.

For any sequence of alternatives encountered in Algorithm \ref{alg1}, we associate to it a binary sequence as follows.  Record a $C$-true choice as \(0\) and a $C$-false choice as \(1\). With deterministic tie breaking, the recorded choices determine every successive formula. Once a sequence of choices in Algorithm \ref{alg1} stops, no longer completed sequence can begin with that entire sequence. We can therefore append zeros to make every record have length \(L\) and still distinguish all completed sequences. Counting the possible positions of the ones gives a number of completed sequences at most
\[
\sum_{r=0}^{\lfloor kK/D\rfloor+1}\binom{L}{r}
\le(\lfloor kK/D\rfloor+2)\Big(\frac{eL}{\lfloor kK/D\rfloor+1}\Big)^{\lfloor kK/D\rfloor+1}
\leq
2^{\left(O_k((\log D)/D)+o_{K}(1)\right)K},
\]
where $o_K(1)\to0$ as $K\to\infty$. Here \(D\) is fixed and $K\to\infty$.  Also, for fixed \(k\), the recurrence \eqref{nibd} makes \(\widetilde C\) at most polynomial in \(D\), so \(\log \widetilde C=O_k(\log D)\) in the binomial estimate.

Thus, for every \(\zeta>0\), we can choose \(D\) and a constant \(A\ge1\) so that at most \(A2^{\zeta K}\) formulas are discarded or kept for exact counting, for every \(K\). Since each split produces exactly two formulas, the total number of formulas processed, including the original formula and all intermediate ones, is at most \(2A2^{\zeta K}-1\).

\textbf{Step 2. Exact calculation at the surviving leaves (conclude the analysis of Algorithm \ref{alg1}).} At a regular leaf (i.e. a formula $H$ that the algorithm retains for exact counting), no width has a high-occurrence variable (if a variable $x$ occurs in more than $d_j(h_j)$ clauses of width $j$, then $H$ would be split again in Algorithm \ref{alg1}); and every clause contains a variable from the greedy packing (i.e. a maximal set of disjoint clauses).  So, the number of clauses of $H$ is at most
\[
k(K-1)(2+\sum_{j=2}^{k}d_j(h_j))
\stackrel{\eqref{diddef}}{\leq}
kK\sum_{i=1}^{k}D_{i}
\stackrel{\eqref{nibd}\wedge\eqref{hjdef}}{=}O_{k,D}(K),
\]
and its number of active variables (i.e. variables appearing in at least one clause of $H$) is at most $k$ times the number of clauses, which is \(O_{k,D}(K)\). If necessary, rename these active variables with a linear ordering as $y_1,y_2,\ldots,y_{O_{k,D}(K)}$, and apply the subexponential exact counting algorithms from the disproof of ETH \cite{I.5, I.6}, to compute this leaf's satisfaction probability over its active variables, as all other variables are free. This costs \(2^{o(K)}\) time for fixed \(k,D\); all
resulting densities have dyadic denominators of \(O_{k,D}(K)\) bits. Sum them over the disjoint surviving
leaves in the sum \eqref{pdef} to obtain \(a\).

Let $q\colonequals 1-2^{-k}$ and \(b\colonequals-\log_{2}q>0\). Choose \(\zeta <b\), then
\begin{equation}\label{kdef}
K\colonequals\left\lceil\frac{\log_2 B+\log_2 A}{b-\zeta}\right\rceil.
\end{equation}
The total missing mass (i.e. the fraction of $\alpha\in\{0,1\}^n$ from \eqref{pdef} that were discarded in the first part of Algorithm \ref{alg1}) is at most \(A2^{\zeta K}q^{K}\le B^{-1}\) by definition of $K$, and $B$ was defined at the start of the theorem.  We therefore have
$$p(F)-a=\sum_{H\text{ discarded}}p(H)\leq B^{-1}.$$

\textbf{Step 3.  Bounding the run time}.  All current clauses of width at least two
are subclauses of original clauses. The only other clauses are units on original variables, so a node can be
represented in \(O_{k}(s)\) space. For fixed \(k,D\) its normalization, packing and sunflower searches take
\(O_{k,D}(s)\) indexed word operations. For normalization, list all subsets of each clause tagged by their
source, group equal keys by radix sorting fixed-length signed literal tuples, and delete any clause for which
a proper subset is present. All variable labels and source indices range over \(O_{k}(s)\) values. For the
sunflower search a scan gives all degrees; at the chosen literal extend the greedy packing by comparing against
the constant number of chosen petals at each of at most \(k\) levels. Renaming the terminal variables avoids
applying a polynomial input-size overhead of the exact counter to the original \(s\). Dyadic additions of
\(O_{k,D}(K)\) bits cost at most a polynomial in \(K\), absorbed in \(2^{o(K)}\).

Each formula retained for exact counting has $O_{k,D}(K)$ active variables and clauses, so counting its satisfying assignments takes \(2^{o(K)}\) time. There are at most \(A2^{\zeta K}\) such formulas by Step 1. Their total counting time is therefore at most \(A2^{\zeta K}2^{o(K)}\).

For each formula processed, including intermediate and discarded formulas, simplifying its clauses, finding a greedy packing, and searching for a sunflower take \(O_{k,D}(s)\) time. Over all formulas, this costs \(O_{k,D}(s2^{\zeta K})\), with \(A\) fixed.

The total run time is therefore
\[
O_{k,D}\bigl(s2^{\zeta K+o(K)}\bigr)=O_{k,D}\bigl(sB^{\zeta/(b-\zeta)+o(1)}\bigr).
\]
The equality follows since $K=\Theta(\log B)$ by \eqref{kdef}, so $o(K)=o(\log B)$, hence
\[
\zeta K+o(K)
\stackrel{\eqref{kdef}}{=}\frac{\zeta}{b-\zeta}\log_2 B+o(\log B)
=\left(\frac{\zeta}{b-\zeta}+o(1)\right)\log_2 B.
\]
Choosing \(0<\zeta<b    \) small enough so that \(\zeta/(b-\zeta)<\eta\) proves the theorem.  The final accounting of parameters is then: choose $k,\eta$ then $\zeta,D$ then $C_1,h_j,D_j,C_j$ then $A,K$.
\end{proof}

\begin{corollary}\label{thm:I:2.2}
\textit{For every fixed \(k\), every explicit width-\(k\) CNF $F$ with $s$ clauses admits a deterministic, advice-free
mechanistic estimator with the sampling-relative variance guarantee \eqref{msp}. For
\(0<\varepsilon \le 1\) its running time is \(O_{k}(s/\varepsilon^{2})\).}
\end{corollary}

\begin{proof}
Fix the context literals, simplify, and return the exact answer for empty conjunctions or
formulas containing an empty clause. Otherwise the remaining formula has a clause showing that $p(F)\le
1-2^{-k}$. Let \(B_{\mathrm{MC}}\colonequals\lceil \epsilon^{-2}\rceil\).  Apply Theorem~\ref{thm:I:2.1} with \(B=B_{\mathrm{add}}\colonequals2^k B_{\mathrm{MC}}\)
and \(\eta\colonequals 1\). For \(e\colonequals p(F)-a\) the two bounds \(0\le e\le p(F)\) and \(e\le B_{\mathrm{add}}^{-1}\) give
\[
e^2\le \frac{p(F)}{B_{\mathrm{add}}}\le \frac{p(F)(1-p(F))}{B_{\mathrm{MC}}}\le \varepsilon^2p(F)(1-p(F)).
\]
\end{proof}

\section{An even faster run time}\label{sec:I:3}

We now prove that a single deterministic algorithm in Theorem \ref{thm:I:2.1} can achieve time \(sB^{o_{k}(1)}\) for each fixed \(k\). We also prove that, for
width $k=3$, its time can be explicitly bounded by
\begin{equation}\label{I:precision}
s\exp\!\left[O\!\left(U\frac{(\log\log U)^{3/4}}{(\log U)^{1/8}}\right)\right],\qquad U\colonequals\log(2B)+e^e.
\end{equation}
Here all logarithms are natural. The exact counting input for the quantitative claim is Theorem 1 of
\cite{I.5}: for a width-\(k\) CNF on \(r\) occurring variables with \(t\) clauses, the deterministic exponent in the run time
is \(O(\min \{k^{2}r\log \log r/\sqrt{\log r},kt/\sqrt{\log t}\})\), with small arguments bounded by
constants. Polynomial costs for compact binary encodings do not change the bounds below.

\textit{Uniform choice of thresholds.} Use the branching proof of Theorem \ref{thm:I:2.1}, including its convention of
retaining unit clauses. Use the same cutoff \(K\), but now allow \(D\) to grow with \(K\). For fixed \(k\), the occurrence
thresholds and the mark bounds \(C_{i}\) in that proof are fixed polynomials or are bounded by fixed polynomials
in \(D\). Choose a positive integer \(r_{k}\) bounding the degree of a polynomial majorizing the total
occurrence threshold $2+\sum_{j=2}^{k}d_j(h_j)$. Then there are \(O_{k}(D^{r_{k}}K)\) clauses at each surviving leaf. By the bounds on the length of a sequence of branching choices and the number of \(C\)-false choices established in Section \ref{secpro}, the total number \(N\) of formulas processed by Algorithm \ref{alg1} satisfies
$
\log N=O_k\left(\frac{K\log D}{D}+\log(KD+2)\right),
$
uniformly for \(D\ge2\).  In particular, choosing
$
D\colonequals\left\lceil(\log(K+3))^{1/(4r_k)}\right\rceil
$
ensures that the total number of formulas processed by Algorithm \ref{alg1} is at most \(e^{o_k(K)}\). Moreover, each formula retained for exact counting contains at most \(O_k(K(\log(K+3))^{1/4})\) clauses and active variables. Consequently, by the quantitative exact counting bound above, its satisfying fraction can be computed in time \(e^{o_k(K)}\). Since processing each formula requires at most \(sD^{O_k(1)}\) additional operations, the total running time of Algorithm \ref{alg1} is at most \(se^{o_k(K)}\).

\textit{Sharper width $k=3$ calculation.} 
We now improve the running time bound when \(k=3\). Modify Algorithm \ref{alg1} by requiring \(D\) petals for a sunflower of width two, \(H_1\colonequals D^2\) petals for a sunflower of width three whose core has size one, and \(H_2\colonequals D\) petals for a sunflower of width three whose core has size two.

Suppose a signed literal occurs in at least \(8H_1H_2\) clauses of width three. Remove this literal from each of these clauses and greedily select as many of the resulting pairs of literals as possible whose variable sets are pairwise disjoint. If at least \(H_1\) such pairs are selected, we have found the desired sunflower with a core of size one. Otherwise, the selected pairs contain at most \(2(H_1-1)\) variables, and every pair contains at least one of these variables, by maximality of the greedy selection. Consequently, some variable occurs in at least \(4H_2\) pairs, and one of its two signs occurs in at least \(2H_2\) pairs. Since the pairs are distinct, their remaining literals involve at least \(H_2\) distinct variables. Restoring the original literal therefore gives a sunflower with a core of size two and \(H_2\) petals. It follows that every formula retained for exact counting contains at most \(O(D^3K)\) clauses, by the same argument as in Step 2 of the proof of Theorem \ref{thm:I:2.1}.

We now bound the number of branching choices. Consider any sequence of choices ending with a formula whose greedy packing contains fewer than \(K\) clauses. By the argument counting marked clauses in Step 1 of the proof of Theorem \ref{thm:I:2.1}, the total number of clauses of width one added during this sequence is \(O(K)\), and the total number of clauses of width two added during this sequence is \(O(DK)\), including clauses subsequently deleted. Each \(C\)-false choice adds either at least \(D\) clauses of width one or at least \(D^2\) clauses of width two. Consequently, the number of \(C\)-false choices is at most
$
O\left(\frac KD+\frac{DK}{D^2}\right)
=O(K/D).
$
Moreover, since every branching choice adds at least one new clause, the total number of choices is \(O(DK)\).

By the same counting argument as in the proof of Theorem \ref{thm:I:2.1}, the logarithm of the total number of formulas processed by Algorithm \ref{alg1} is \(O(K\log D/D)\), for the choice of \(D\) below. On the other hand, the logarithm of the time required to compute the satisfying fraction of each formula retained for exact counting is at most \(O(D^3K/\sqrt{\log K})\). Choosing
$
D\asymp(\log K)^{1/8}(\log\log K)^{1/4}
$
for sufficiently large \(K\) makes both bounds of order
$
O\left(K\frac{(\log\log K)^{3/4}}{(\log K)^{1/8}}\right).
$
An integer \(D\) satisfying the indicated asymptotic bound can be computed using the lengths of the binary representations of \(K\) and \(\lfloor\log_2 K\rfloor\).

\textit{Specifying the cutoff}.  We now specify how to choose the cutoff \(K\), both for the general width-\(k\) algorithm and for the improved width-three algorithm described above. Run the corresponding algorithm successively with
$
K=1,2,4,8,\ldots,
$
choosing \(D\) as a function of \(K\) as specified above. Let \(N_K\) denote the number of formulas discarded during the execution of the algorithm with cutoff \(K\). Stop as soon as
$
N_K(1-2^{-k})^K\le \frac1B.
$
Since each discarded formula has satisfying fraction at most \((1-2^{-k})^K\), this condition guarantees that the total additive error is at most \(1/B\). Moreover, the stopping condition can be checked using only integer arithmetic, since it is equivalent to
$
BN_K(2^k-1)^K\le 2^{kK}.
$
Since the total number of formulas processed by the algorithm is at most \(e^{o_k(K)}\), we have
\[
N_K(1-2^{-k})^K
\le e^{o_k(K)}(1-2^{-k})^K
\le e^{-2^{-k-1}K}
\]
for all sufficiently large \(K\). Consequently, the algorithm terminates with \(K=O_k(\log(2B))\). The additional time required to run the algorithm for successive values of \(K\), to check the stopping condition, and to perform arithmetic operations involving integers of bit length polynomial in \(D\) and \(K\) does not affect the preceding asymptotic running time bounds.

Finally, setting \(B=B_{\mathrm{add}}=2^kB_{\mathrm{MC}}\), as in the proof of Corollary~\(\ref{thm:I:2.2}\), gives the desired squared-error estimate
\[
(a-p(F))^2\le \frac{p(F)(1-p(F))}{B_{\mathrm{MC}}}
\]
for every width-\(k\) formula \(F\).

\textit{The reverse implication.} Suppose a single deterministic algorithm on width-\(k\) CNFs computes a
one-sided additive \(1/B\) estimate in \(sB^{o_{k}(1)}\) time. For a formula on \(r\) occurring variables set
\(B\colonequals2^{r+1}\). The exact count is the unique integer in \([2^{r}a,2^{r}a+1/2]\). Thus \(\lceil2^r a\rceil\)
recovers it in \(s2^{o_{k}(r)}\) time, up to polynomial encoding costs. A two-sided additive estimate gives
the same conclusion with \(B=2^{r+2}\). A pointwise variance-relative estimator of squared error at most
\(p(1-p)/B\) also suffices, by using \(B=2^{2r+2}\). Thus, for fixed width, subpower dependence on precision
and subexponential exact counting imply one another in these respective input-time models.

\section{Real-valued functions of several formulas}\label{sec:I:5}

The main theorem's result extends to real-valued outputs without an assumption on the size of the output
variance. Let \(F_1,\ldots,F_t\) be width-\(k\) formulas on the same set of variables, and let \(H\colon\{0,1\}^t\to\mathbb R\). We wish to estimate the expectation of the random variable
$
Y\colonequals H(F_1(X),\ldots,F_t(X)),
$
where \(X\) is a uniformly random assignment of the variables.  Then $H$ could be a score assigned to the joint truth values of
several 3-SAT tests, including exclusive-or, etc.

\begin{proposition}\label{thm:I:5.1}
\textit{
Fix integers $k,t\geq1$. Let $F_i$ be explicit $k$-CNFs on a common set of
variables, with $s_i$ clauses in $F_i$, and let $H\colon\{0,1\}^t\to\mathbb R$ be given by its table. Put $s\colonequals 1+\sum_{i=1}^{t}s_i + 2^t$.  Given these data and an integer $B\geq1$, a deterministic algorithm using no advice returns a with $(a-\mathbb{E} Y)^2\leq \mathrm{Var}(Y)/B$, $Y=H(F_1(X),\ldots,F_t(X))$, for a uniform assignment $X$. With unit-cost table access and exact real arithmetic, the algorithm
uses $sB^{o_k(1)}$ operations, with a multiplicative constant depending on $k,t$.
 }
\end{proposition}

\begin{proof}
For each \(A\subseteq[t]\), define
\[
m_A\colonequals\Pr(F_i(X)=1\text{ for every }i\in A),
\]
with \(m_{\varnothing}=1\). Since the conjunction of any collection of width-\(k\) formulas is itself a width-\(k\) formula, obtained simply by combining their lists of clauses, we can apply Theorem~\(\ref{thm:I:2.1}\) and its uniform version to obtain estimates \(a_A\) satisfying
$
a_A\le m_A\le a_A+\nu,
$
where \(\nu>0\) will be specified below.

For each \(I\subseteq[t]\), let
\[
p_I\colonequals\Pr\big(F_i(X)=1,\,\forall\,i\in I
\text{ and }F_i(X)=0,\,\forall\,i\notin I\big).
\]
By the inclusion-exclusion principle,
$
p_I=\sum_{J\subseteq[t]\setminus I}(-1)^{|J|}m_{I\cup J}.
$
We obtain a lower bound for \(p_I\) by replacing \(m_{I\cup J}\) with \(a_{I\cup J}\) whenever \(|J|\) is even, and with \(a_{I\cup J}+\nu\) whenever \(|J|\) is odd. If the resulting lower bound is negative, replace it by zero. Denote the resulting estimate by \(\ell_I\). Since the preceding sum contains \(2^{t-|I|}\) terms, each of which is estimated with additive error at most \(\nu\), we have
\[
0\le\ell_I\le p_I,\qquad
p_I-\ell_I\le 2^{t-|I|}\nu.
\]

Consequently, the total error in estimating these probabilities satisfies
\[
\delta\colonequals 1-\sum_{I\subseteq[t]}\ell_I
=\sum_{I\subseteq[t]}(p_I-\ell_I)
\le \nu\sum_{I\subseteq[t]}2^{t-|I|}
=3^t\nu.
\]
Choosing
$
\nu\colonequals\frac{1}{3^t(B+1)}
$
ensures that \(\delta\le 1/(B+1)\). Our algorithm returns the estimate
\[
a\colonequals
\frac{\sum_{I\subseteq[t]}\ell_I H(\mathbf1_I)}{1-\delta},
\]
where \(\mathbf1_I\in\{0,1\}^t\) denotes the indicator vector of \(I\).

It remains to bound the squared error of this estimate. Write \(\mu=\mathbb EY\). If \(\delta=0\), then \(\ell_I=p_I\) for every \(I\), so \(a=\mu\). Otherwise, define
$
b\colonequals
\frac{\sum_{I\subseteq[t]}(p_I-\ell_I)H(\mathbf1_I)}{\delta}.
$
By construction,
\[
\mu=(1-\delta)a+\delta b.
\]
Applying Jensen's inequality separately to the two sums below gives
\[
\begin{aligned}
\operatorname{Var}(Y)
&=\sum_I\ell_I\big(H(\mathbf1_I)-\mu\big)^2
+\sum_I(p_I-\ell_I)\big(H(\mathbf1_I)-\mu\big)^2\\
&\ge (1-\delta)(a-\mu)^2+\delta(b-\mu)^2
=\frac{1-\delta}{\delta}(a-\mu)^2.
\end{aligned}
\]
Rearranging and using \(\delta\le 1/(B+1)\), we conclude that
\[
(a-\mathbb EY)^2
\le\frac{\delta}{1-\delta}\operatorname{Var}(Y)
\le\frac{\operatorname{Var}(Y)}{B}.
\]
Finally, the algorithm requires estimating the satisfying fractions of at most \(2^t\) width-\(k\) formulas. Computing all of the estimates \(\ell_I\) by inclusion-exclusion requires a total of \(3^t\) terms. For fixed \(t\), these quantities are constants. If the values of \(H\) are rational, the algorithm can compute \(a\) exactly using rational arithmetic, with an additional computational cost polynomial in \(\log(2B)\) and the bit lengths of the values of \(H\).
\end{proof}

\end{document}